\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Stability of octagon animals]{A triangulation estimate for nearly dense\\ connected arrangements of regular octagons}
\begin{abstract}
For unit centre spacing let $D=\sqrt2-1/2$ and let $T$
be the excess of convex hull area over $Dn$, plus one,
for an edge-connected animal of $n$ regular octagons.
We find $2n-O(T)$ triangular faces on the centres, each
with a prescribed whole-side tree edge as base and third
point close to the optimal stagger. The sum of the errors
in the stagger vectors is $O(T)$. The proof uses empty
octagons and the impossibility of two adjacent triangles
attaining the critical area when one is obtuse.
\end{abstract}
\maketitle

\section{The estimate}
Take regular octagons of apothem $1/2$ with disjoint
interiors and connected graph of shared whole sides, as
in the minimum problem of \cite[II.10]{K}. Opposite
sides are parallel, so all cells are translates of
$B/2$ after a rotation, where
\[
 B=\{(x,y): |x|,|y|\le1,\quad |x|+|y|\le\sqrt2\}.
\]
The centres are separated by one in the norm of $B$.
Write $P$ for their convex hull, $p$ for its perimeter
and put
\[
       D=\sqrt2-1/2,\qquad T=|P+B/2|-Dn+1 .
\]
Fix a spanning tree of the whole-side edges. These have
unit length and directions at multiples of $\pi/4$.

\begin{theorem}\label{main}
There is a connected plane straight line graph on the
centres containing this tree, obtained by adding sides of
$2n-O(T)$ triangular faces of the following form. Each
has precisely one tree edge. In coordinates with that edge
from $(0,0)$ to $(1,0)$ and the third vertex above it,
the third vertex is
\[
              (1/2+u,D+v),\qquad |u|\le v\le 0.001 .
\]
The sum of $v$ over these faces is $O(T)$. All other
face boundaries combined have $O(T)$ edge occurrences,
including the outside face.
\end{theorem}

We use two prior facts from \cite{Even}. First the least
determinant of a lattice avoiding the interior of $B$
away from the origin is $D$. Second, Oler's inequality
\cite{O} and the inscribed disk give
\[
 n\le |P|/D+p/2+1,\qquad
 |P+B/2|\ge D(n-1)+|B/2|+(1-D)p/2 .
\]
Thus $p+1=O(T)$ and $\sqrt n=O(T)$ by unit separation.
We will need that a lattice attaining $D$ has at least
three opposite pairs on the boundary of $B$. Indeed in
the shortest vector calculation of \cite[Section 2]{Even}
one vector is $(1,t)$ after symmetry, and a second is
$(x,y)$ with $0\le x<1$. At equality $0<x<1$, and
both lower bounds $y\ge f(x)$ and $y-t\ge f(1-x)$ must
be equalities since their averaging weights are positive.
Here
\[
                     f(x)=\min(1,\sqrt2-x)
                  \qquad (0\le x\le1).
\]
The three contacts are the basis vectors and their
difference.

\section{A local area inequality}
Call a triangle admissible here if its vertices have
mutual $B$-distances at least one and lie on a translate
of $R\partial B$ for some $0<R\le1$. Use doubled areas.
The vertices cannot be collinear since each facet has
Euclidean length at most $2(\sqrt2-1)<1$.

\begin{lemma}\label{critical}
Every admissible triangle has doubled area at least $D$.
For an obtuse equality triangle write $Z$ for the obtuse
vertex and $X,Y$ for the other two. With the centre of
the witnessing octagon as origin one has
\[
       R=1,\qquad X+Y=Z,\qquad X-Z,Y-Z\in\partial B .
\]
\end{lemma}
\begin{proof}
Use the vectors $a,b$ from the largest angle as lattice
basis. For an angle in $[\pi/3,\pi/2]$ this lattice is
admissible. A combination with some coefficient of
magnitude at least two has Euclidean length at least
$2\sin(\pi/3)$ by perpendicular projection. The sum
has length at least $\sqrt2$, and the other required
vectors are triangle sides.

In the obtuse case use coordinates with the witnessing
centre as origin and $Z=(R,h)$ by octagonal symmetry.
Write $a=X-Z=(-u,y)$ and $b=Y-Z=(-v,-w)$ with
$u,v\ge0$ and $y,w>0$, interchanging $X,Y$ if necessary.
The vertical signs are opposite by the obtuse angle.
We claim $u+v\ge1$. Otherwise both are below one and
\begin{align*}
 f(u)+f(v)&\le y+w\\
 &\le\min(R,(\sqrt2-1)R+u)+\min(R,(\sqrt2-1)R+v)\\
 &\le f(1-u)+f(1-v).
\end{align*}
The first line uses separation and the second the facet
inequalities at $X,Y$. But $u<1-v$, $v<1-u$ and one of
$1-u,1-v$ is greater than $1/2>\sqrt2-1$, forcing the
opposite strict inequality by monotonicity of $f$.
Now positive integer combinations of both vectors have
horizontal component of magnitude at least one and
combinations with opposite signs have length at least
$\sqrt2$. Thus the lattice is also admissible here.

The determinant lower bound proves the assertion on area.
For obtuse equality the three contact pairs require a
positive combination on $\partial B$, hence $u+v=1$.
If one of $u,v$ were zero the determinant would be at
least one by vertical separation on that side. Therefore
the only possible positive contact using both is $a+b$,
and both $a,b$ must also be contacts. In the displayed
bounds the two extreme sums agree. For $R<1$ the last
comparison would be strict, so $R=1$. Equality gives
$y=f(u)$, $w=f(v)$ and $h+y=f(1-u)=w$.
Thus $a+b=-Z$ and the claimed relations follow.
\end{proof}

\begin{lemma}\label{neighbour}
In a triangulation by admissible triangles with empty
witnessing octagons, a triangle with largest angle
at least $\pi/2$ and the triangle across its longest side
cannot both have doubled area arbitrarily close to $D$.
There is a uniform positive gap in at least one.
\end{lemma}
\begin{proof}
Otherwise take a convergent subsequence after translation
and selection of the common side. All vertices and centres
involved stay bounded, and nondegeneracy follows from
Lemma~\ref{critical}. Right angles have doubled area at
least one, so the first triangle is obtuse at equality.
Use the preceding notation and let $l=|X-Y|$.
Then $\sqrt2<l<2.18$. The foot of the opposite vertex
$W$ of the second triangle lies on the segment $XY$.
Indeed an obtuse angle at $X$ or $Y$ would make $XY$
a contact vector by Lemma~\ref{critical}, impossible
since $\max_{z\in B}|z|<1.09$.

Both heights are $D/l<0.66$. As the midpoint of $XY$
is $Z/2$, the line through $W$ parallel to $XY$ passes
through the origin. The foot is at distance greater than
$0.75$ from either end by unit separation. Its displacement
from the midpoint along the line is at most $l/2-0.75$.
Projecting along the common edge now gives
\[
               |W|\le |Z|/2+l/2-0.75<1 .
\]
This contradicts emptiness of the first witnessing
octagon, which contains the open unit disk.
\end{proof}

\section{A triangulation with a buffer}
Add sites in the closed Euclidean four-neighbourhood of
$P$, maintaining unit $B$-separation, until no more can
be added. This terminates by Euclidean separation and
boundedness. Every point of the neighbourhood is now
at $B$-distance strictly less than one from some site.
Oler's inequality applied to the enlarged hull shows
that the number of added sites is $O(T)$, since area
increases by at most $4p+16\pi$ and perimeter by at most
$8\pi$. All original sites are strictly interior to the
enlarged hull. Indeed in each unit direction a point
three units from such a site in that direction has a site
within Euclidean distance $1.09$.

Use a limiting convex distance Delaunay triangulation.
For precision, approximate the norm of $B$ by the
$\ell^{2m}$ norm of the four scalar products with
unoriented facet normals. The unit balls are smooth
and strictly convex and converge to $B$. Perturb the
sites by amounts tending to zero into general position
for each norm. We use the planar Delaunay theorem for
smooth strictly convex distances as recalled in
\cite[Section 3]{S}. Empty homothets through triples
give a triangulation of the hull, with pairs admitting
a strictly empty homothet as edges. The perturbations
can avoid collinear triples and cocircular quadruples
since a noncollinear triple has a unique circumcircle
for these norms.

Pass to a fixed combinatorial triangulation along a
subsequence. Each whole-side edge belongs to it since
the half-size ball at its midpoint through the two
sites is strictly empty of other sites. Indeed another
site there would have Euclidean distance at most $0.545$
from the midpoint and hence distance below one from
at least one endpoint by the squared distance identity.
This strict test persists for nearby sites and balls.

Every triangle incident with an original site has a
limiting empty witnessing ball of radius at most one.
Otherwise along a subsequence of radii above one take
the internally tangent unit homothet at that vertex.
It has empty interior of sites by containment. Its
centre stays in the four-neighbourhood, so in the limit
it contradicts strict covering. Thus centres of the
witnesses are bounded and the claim follows by passing
to limits. In particular all triangles incident with
an original site remain nondegenerate.

\section{Counting and stability}
There are $2n+O(T)$ triangles by Euler's formula because
all hull vertices are added sites. At most $O(T)$ triangles
meet an added site. Those using only added sites satisfy
this by planarity of the induced graph. For mixed triangles
each added site has only boundedly many adjacent original
sites since their distances are at most $2.18$ by the
witnessing balls. Count incidences with the mixed edges.
Thus there are $2n+O(T)$ all-original triangles. Their
doubled areas sum to at most $2|P|\le2Dn+O(T)$ since
they have disjoint interiors also in the limit. By
Lemma~\ref{critical} their total surplus above $D$ per
triangle is $O(T)$.

Discard all-original triangles of surplus above a sufficiently
small positive constant. By Lemma~\ref{neighbour} only
$O(T)$ further nonacute triangles remain, since each has
a neighbour already discarded or using an added site and
each neighbour is counted at most three times. The resulting
acute triangles have at most one tree edge each. Two
unit edges in mesh directions in an acute triangle would
make an angle $\pi/4$, incompatible with unit separation
of their ends. There are $2(n-1)$ tree edge incidences
before discarding triangles because the original sites
are interior. Thus $2n-O(T)$ acute triangles remain with
one tree edge each.

With that edge horizontal as in the theorem, the third
point $(x,y)$ satisfies $0<x<1$ by acuteness and
\[
     y\ge f(\min(x,1-x))=\min(1,D+|x-1/2|).
\]
Since $y$ is its doubled area, keeping surplus at most
$0.001$ proves the required bounds, including the sum.
The tree and the edges of the retained triangles form
a plane graph. Indeed proper crossings cannot appear in
the limit and every retained edge has length less than
two, excluding passage through another centre or overlap
by unit separation. The retained triangles have no
interior sites by emptiness, so are faces. Finally
Euler's formula bounds the edge count by $3n-6$ for
$n\ge3$. Subtracting the retained face incidences from
twice this edge count leaves only $O(T)$ occurrences.
This proves Theorem~\ref{main}, with the smaller cases
absorbed in the constants.

The Lean file \texttt{Item21OctStability.lean} checks
the cap comparisons, equal contact relation, numerical
bounds in the neighbour argument and elementary count
and stagger inequalities. The triangulation and geometric
arguments remain written proofs.

\end{document}